\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.03in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{16426D}
\usepackage[colorlinks=true,allcolors=linkblue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\poly}{poly}
\newcommand{\F}{\mathbb{F}_2}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\supp}{\mathcal{S}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\One}{\mathsf{One}}

\title{Quadratic Quantum Query Complexity of\\Hamiltonicity and Exact Metric TSP}
\newcommand{\authordagger}{\usefont{OMS}{cmsy}{m}{n}\symbol{121}}
\newcommand{\corresponding}{\raisebox{4.35bp}{\scriptsize\authordagger}}
\author{Tianhang Lu\hfill Runtian Ren\hfill Shengcai Liu\corresponding\hfill Ke Tang}
\date{}
\newcommand{\affiliation}{%
  Guangdong Provincial Key Laboratory of Brain-Inspired Intelligent Computation\\
  Department of Computer Science and Engineering\\
  Southern University of Science and Technology, Shenzhen 518055, China}
\newcommand{\contactemail}{liusc3@sustech.edu.cn}
\hypersetup{
  pdftitle={Quadratic Quantum Query Complexity of Hamiltonicity and Exact Metric TSP},
  pdfauthor={Tianhang Lu, Runtian Ren, Shengcai Liu, Ke Tang}
}

\makeatletter
\renewcommand{\maketitle}{%
  \begingroup
  \centering
  \vspace*{-45.86bp}%
  {\LARGE\bfseries \@title\par}
  \microtypesetup{protrusion=false,expansion=false}
  \usefont{OT1}{cmr}{m}{n}
  \vspace{6.96bp}
  {\large\makebox[350bp][s]{\@author}\par}
  \vspace{4.5bp}
  {\small\setlength{\baselineskip}{12.8bp}\affiliation\par}
  \vspace{2.85bp}
  {\footnotesize\usefont{OT1}{cmtt}{m}{n}\contactemail\par}
  \vspace{2.73bp}
  {\footnotesize\raisebox{3.55bp}{\fontsize{7}{8}\selectfont\authordagger}\kern0.8bp Corresponding author.\par}
  \vspace{-0.66bp}
  \endgroup
}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
Suppose a tour through $n$ cities has one edge of length two and all other edges of length one.
Can we save the last unit?
We prove that this decision requires $\Omega(n^2)$ bounded-error quantum distance queries even for symmetric metrics with all nonzero distances in $\{1,2\}$.
Thus the exact traveling salesman problem (aka TSP) and adjacency-matrix Hamiltonicity both have quadratic quantum query complexity.
The proof constructs a Boolean function with linear query complexity whose accepting inputs have small witnesses.
We place the bits of every possible witness on an induced matching in a common dense graph.
A Boolean circuit selects the endpoints, and a Hamiltonian cycle checks the corresponding bits using a linear number of vertices.
\end{abstract}

\section{Saving one unit}\label{sec:saving}

A query to a symmetric distance matrix $w$ maps $|i,j,z\rangle$ to $|i,j,z\oplus w(i,j)\rangle$ in a fixed binary encoding.
An adjacency query returns one bit in the same way.
We count worst-case queries, allow arbitrary input-independent computation between them, and require success probability at least $2/3$ on every promised input.
All graphs are simple.
We use base-two logarithms.

\begin{theorem}\label{thm:main}
For all sufficiently large $n$, consider symmetric metrics with distances one or two between distinct cities, with
$$
w(i,i+1)=1 \quad (1\le i<n), \qquad w(n,1)=2.
$$
Deciding whether the optimum in the traveling salesman problem (aka TSP) is $n$ or $n+1$ requires $\Omega(n^2)$ quantum queries.
Equivalently, deciding Hamiltonicity takes $\Theta(n^2)$ adjacency queries even with a specified spanning path whose endpoints are nonadjacent.
\end{theorem}

For a graph, give each edge length one and each nonedge length two.
The triangle inequality holds since two positive lengths sum to at least two.
The specified path closes to a tour of cost $n+1$, and a tour of cost $n$ is exactly a Hamiltonian cycle.
Reading the full matrix gives the upper bound for both problems.

The one-cycle versus two-cycle instances of D\"urr et al.~\cite[Theorem~23]{DHHM} give an $\Omega(n^{3/2})$ bound for unrestricted exact metric TSP.
This argument works with only $O(n)$ unit edges.
On arbitrary graphs, a Hamiltonian cycle still has a certificate of just $n$ edges.
Similar issues arise in detecting fixed subgraphs, where Gilani and Zhou~\cite{GZ} obtain exponents approaching two as the pattern grows.
We use a different source of hardness, a bitwise linear test chosen from a family of small subsets.
The proof builds on the negative-weight adversary method~\cite{HLS} and the matrix construction of Belovs and \v{S}palek~\cite{BS}.

The exponent $3/2$ is also a barrier for nonnegative adversary matrices here.
For each positive graph $X$, fix the $n$ edges of a Hamiltonian cycle as $C_X$.
For a nonnegative matrix $\Gamma$ between positive and negative graphs choose nonnegative unit top singular vectors $u,v$, and put $u_e(X)=u(X)\ind[e\in C_X]$.
Every negative graph differs on some edge of $C_X$, so
$$
\norm{\Gamma}\le \sum_e u_e^\top(\Gamma\circ\Delta_e)v \le \sqrt{\tbinom{n}{2}n}\ \max_e\norm{\Gamma\circ\Delta_e}.
$$
Here $\Delta_e$ indicates disagreement at edge $e$, and the last step uses $\sum_e\norm{u_e}^2=n$.
The construction below uses signed entries.

\paragraph{Proof strategy.}
There are $M$ words of $L$ bits each, with $ML=\Theta(n^2)$.
An accepting witness specifies $k$ words and their bits, with $kL$ polylogarithmic in $n$.
Each bit is stored on one edge of a bipartite graph.
Selecting the endpoints of two edges could accidentally allow the two crossed pairs.
For example, a matching test on a complete two-by-two rectangle cannot tell which diagonal was intended.
We arrange that all $kL$ selected edges form an \emph{induced matching}, so only the intended pairs are available.
Two separate constructions enforce this property within a word and between words.

The main constraint on the family of witnesses is probabilistic.
For each small set of marked words, a random witness must rarely contain many marked words.
Section~\ref{sec:lower} explains why this suffices for a linear quantum lower bound.
Section~\ref{sec:sampling} supplies the distribution.
Sections~\ref{sec:placement} and~\ref{sec:cycle} implement the test while keeping the vertex count linear in $\sqrt{ML}$.

\section{A bit-query lower bound}\label{sec:lower}

Write $[M]=\{1,\ldots,M\}$, $N=ML$, and let $X$ denote $M$ words $X_i\in\F^L$.
A query returns one bit of one word.
Let $\mu$ denote a distribution on $k$-subsets of $[M]$, with support $\supp$.
Fix a constant $0<\delta<1$.
The required condition is
\begin{equation}\label{eq:tail}
\Pr_{S\sim\mu}\bigl[|S\cap A|\ge k/25\bigr]\le N^{-2} \qquad \text{for every } A\subseteq[M]\text{ with } |A|\le\delta M.
\end{equation}

\begin{lemma}\label{lem:lower}
Suppose $k=\Theta(\log M)$, $s=\lceil k\log M\rceil$, $L\ge 16s$, and \eqref{eq:tail} holds.
There is a public binary $s\times L$ matrix $P$ for which the function
\begin{equation}\label{eq:function}
f(X)=\ind\left[\exists S\in\supp\quad \sum_{i\in S}PX_i=0\text{ in }\F^s\right]
\end{equation}
requires $\Omega_\delta(N)$ bounded-error quantum bit queries.
\end{lemma}

\begin{proof}
Choose $P$ so that $\wt(P^\top z)\ge L/4$ for every nonzero $z\in\F^s$, where $\wt$ denotes Hamming weight.
With independent uniform entries, the failure probability for a fixed $z\ne 0$ is at most $\exp(-L/8)$ by Hoeffding's inequality.
A union bound gives the choice since $2^s\exp(-L/8)<1$.
In particular $P$ has full row rank.

For each $S$ put $U_S=S\times[L]$, and let $K_S\subseteq\F^N$ denote the subspace on which the test in \eqref{eq:function} for $S$ succeeds.
It has codimension $s$.
Every nonzero element of $K_S^\perp$ is supported on $U_S$ and repeats some $P^\top z\ne 0$ on its $k$ words.
Its weight is at least $kL/4$.
At most $\binom{M}{k}2^{-s}\le 1/k!\le 1/2$ of all inputs are positive for $k\ge 2$.

\paragraph{Adversary matrix.}
We use a real matrix with positive row labels and negative column labels.
Repeated input labels are allowed.
The negative-weight adversary bound in this form~\cite[Definition~6 and Theorem~7]{BS} is
$$
Q_2(f)=\Omega\left(\frac{\norm{\Gamma}}{\max_j\norm{\Gamma\circ\Delta_j}}\right), \qquad \Delta_j[X,Y]=\ind[X_j\ne Y_j],
$$
where $j$ indexes a single raw bit, $\circ$ denotes entrywise product, and the norms are spectral.
We build and analyze the matrix directly since $k$ grows and a query reveals only one bit.

Let $\chi_a(X)=2^{-N/2}(-1)^{a\cdot X}$ denote the normalized Walsh characters.
Write $R_S$ for restriction to rows in $K_S$, and set
$$
T=\lfloor\delta N/128\rfloor, \qquad r=\lfloor kL/10\rfloor, \qquad c_S(a)=(T-\wt(a))_+\,\ind[\wt(a|_{U_S})\le r],
$$
where $v_+=\max(v,0)$.
Stack the following blocks vertically, with common columns indexed by all $N$-bit strings,
$$
G_S=\sqrt{\mu(S)}\,2^{s/2}R_S\sum_{a\in\F^N}c_S(a)\chi_a\chi_a^\top, \qquad S\in\supp.
$$
Write $\widetilde\Gamma$ for this stack.
Each row $(S,X)$ has positive input label $X$.
Keep only negative columns to obtain $\Gamma$.

The vectors $2^{s/2}R_S\chi_a$ with $\wt(a|_{U_S})\le r+1$ are orthonormal for sufficiently large $M$.
Each has norm one.
Two different frequencies in this range have a difference with weight at most $2(r+1)<kL/4$ on $U_S$, so the difference is outside $K_S^\perp$.
The corresponding character has zero sum over $K_S$.
In particular only the constant character among these has nonzero mean.
Multiplying the stack from the left by the unit vector formed from $\sqrt{\mu(S)}$ times the unit constant vector in each row block gives $T\chi_0^\top$.
Restricting to negative columns retains at least half the squared norm.
Thus
\begin{equation}\label{eq:norm}
\norm{\Gamma}\ge T/\sqrt{2}.
\end{equation}

\paragraph{Effect of one query.}
Let $Z_j$ multiply each input basis vector by $(-1)^{X_j}$, on the full input space or on the restricted rows as appropriate.
Since
$$
G_S\circ\Delta_j=(G_S-Z_jG_SZ_j)/2 \quad\text{and}\quad Z_j\chi_a=\chi_{a+e_j},
$$
the masked block sends $\chi_a$ to
$$
\frac{\sqrt{\mu(S)}}{2}\bigl(c_S(a)-c_S(a+e_j)\bigr)2^{s/2}R_S\chi_a.
$$
A nonzero coefficient implies $\wt(a|_{U_S})\le r+1$, so the preceding orthogonality applies even at the cutoff.
Distinct Walsh columns remain orthogonal in the vertical stack.
Since deleting columns cannot increase the norm,
\begin{equation}\label{eq:mask}
\norm{\Gamma\circ\Delta_j}^2 \le \tfrac14\max_a \E_{S\sim\mu}\bigl[(c_S(a)-c_S(a+e_j))^2\bigr].
\end{equation}

The difference is at most one in absolute value unless the local cutoff changes.
In this exceptional case, a nonzero difference implies both $\wt(a)\le T+1$ and $\wt(a|_{U_S})\ge r$.
For any such fixed frequency $a$, mark the words on which it has weight at least $L/32$.
At most $32(T+1)/L\le\delta M$ words are marked for large $M$.
If fewer than $k/25$ selected words are marked, the local weight is at most $kL/25+kL/32<r$.
By \eqref{eq:tail} the exceptional event with nonzero difference has probability at most $N^{-2}$.
Its magnitude is at most $T$.
Equation~\eqref{eq:mask} gives a squared norm at most $(1+T^2/N^2)/4$, uniformly in $j$.
Together with \eqref{eq:norm} this proves the lemma.
\end{proof}

\section{Sampling induced matchings}\label{sec:sampling}

We next arrange words in a square array of cells.
Let $D=2^d$, $k=\lfloor d/2\rfloor$, and let $F$ denote the bipartite graph with a copy of $\F^d$ on each side.
A cell $(x,y)$ is present when $x\cdot y=1$ in $\F$.
Each present cell holds the same positive number of words.
A valid ordered list of $k$ cells satisfies
\begin{equation}\label{eq:cells}
x_i\cdot y_j=\ind[i=j] \qquad (1\le i,j\le k).
\end{equation}
Thus the cells form an induced matching of $F$.

\begin{lemma}\label{lem:sampling}
Suppose $N=ML\le D^{10}$, where $M$ counts all words in the array.
For $\delta=2^{-4096}$ and all sufficiently large $d$, there exists a distribution $\mu$ satisfying \eqref{eq:tail} whose support consists of exactly the sets of $k$ words obtained by choosing one word in each cell of a list satisfying \eqref{eq:cells}.
\end{lemma}

\begin{proof}
After $t$ choices, let $R$ denote the orthogonal complement of the span of the selected column labels, and $C$ the orthogonal complement of the span of the selected row labels.
Initially both spaces are $\F^d$.
Choose a uniform edge $(x,y)$ in $R\times C$, and a uniform word in that cell.
Replace $C$ by $C'=C\cap x^\perp$ and $R$ by $R'=R\cap y^\perp$.

The selected pairs satisfy \eqref{eq:cells} at every step, so each side has $t$ linearly independent labels.
The pairing between $R$ and $C$ is nondegenerate.
Indeed, a vector in $R\cap C^\perp$ is a linear combination of the selected row labels orthogonal to all selected column labels, hence zero.
Both spaces have size $m=D/2^t$.
There are $m(m-1)/2$ current edges.
Equivalently, choose $x$ uniformly in $R\setminus\{0\}$, then $y$ uniformly among the $m/2$ columns with $x\cdot y=1$.
Each step halves both sizes.
Every list satisfying \eqref{eq:cells} has positive probability in its given order.
Forgetting the order gives the stated support.

\paragraph{Controlling the density of marked words.}
Fix any set $A$ of at most $\delta M$ marked words.
Let $w_{xy}$ denote their fraction within a present cell, and put $w_{xy}=0$ for absent cells.
Write
$$
\rho(R,C)=\frac{1}{|R||C|}\sum_{x\in R,\,y\in C}w_{xy}.
$$
Initially $\rho\le\delta$ since all present cells have the same size.
Given the history, the next word is marked with probability $2m\rho/(m-1)\le 4\rho$.

For the first restriction put $g_y=m^{-1}\sum_{z\in R}w_{zy}$.
Then
$$
\rho(R,C')-\rho(R,C)=\frac{1}{m}\sum_{y\in C}(-1)^{x\cdot y}g_y.
$$
Summing the squares of the right side over all $x\in R$ gives $m^{-1}\sum_{y\in C}g_y^2\le 1$ by character orthogonality.
The mean square for uniform nonzero $x$ is at most $1/(m-1)\le 2/m$.
Conditional on this $x$, set $h_z=|C'|^{-1}\sum_{u\in C'}w_{zu}$.
The second increment equals $m^{-1}\sum_{z\in R}(-1)^{z\cdot y}h_z$.
Its squared values sum to at most one over all $y\in C$.
Conditioning on $x\cdot y=1$ leaves $m/2$ possibilities, so its conditional mean square is at most $2/m$.

Call a step bad if either increment exceeds $\delta/k$ in absolute value.
At every history its conditional probability is at most
$$
b_D=\frac{4k^2}{\delta^2\sqrt{D}},
$$
since $m\ge\sqrt{D}$.
A good step increases $\rho$ by at most $2\delta/k$.
Even on a bad step $\rho$ grows by at most a factor of four, since both dimensions halve and the weights are nonnegative.

\paragraph{The tail.}
The probability of at least $100$ bad steps is at most $\binom{k}{100}b_D^{100}\le D^{-35}$ for sufficiently large $D$, by conditioning successively at any specified steps.
At every history with fewer than $100$ bad steps so far, we have $\rho\le 4^{100}(\delta+2\delta)$.
Thus the probability of a marked word at the next step is at most $p=12\cdot 4^{100}\delta\le 2^{-3800}$.
Count a hit only if fewer than $100$ bad steps preceded it.
For any specified $u$ steps the probability of counted hits at all of them is at most $p^u$, again by successive conditioning.
Consequently
$$
\Pr\bigl[|S\cap A|\ge k/25\bigr]\le D^{-35}+2^k p^{\lceil k/25\rceil}\le 2D^{-35}\le N^{-2}
$$
for large $d$, using $k\ge d/3$.
This proves \eqref{eq:tail} without any independence assumption on the selected cells.
\end{proof}

\section{Placing the bits in a dense graph}\label{sec:placement}

\begin{lemma}\label{lem:tiles}
For every sufficiently large power of two $L$, put $h=L^4$.
There is a bipartite graph with $h$ vertices per side whose edges partition into $J$ induced matchings of size $L$, with $h^2/(4L)\le J\le h^2/L$.
\end{lemma}

\begin{proof}
Write $L=2^r$, $a=2r$.
Label the vertices on each side by strings in $\F^{2a}$.
Join strings at Hamming distances $t$ with $a\le t\le a+\lfloor a/16\rfloor$.
For independent uniform strings the distance is symmetric about $a$ and has variance $a/2$.
Chebyshev's inequality gives edge density at least $1/2-128/a\ge 1/4$ for large $a$.

For each allowed $t$ choose a binary linear map $G_t:\F^r\to\F^t$ whose nonzero inputs have output weight greater than $t-a$.
With independent uniform entries and a fixed nonzero input, the output weight $W$ is binomial with parameters $t,1/2$.
Hence
$$
\Pr[W\le t-a]\le 4^{t/16}\E[4^{-W}]=(4^{1/16}\cdot 5/8)^t<2^{-t/2}.
$$
A union bound over $2^r-1$ inputs suffices since $t\ge 2r$.
Each such map is injective.

Group edges by the set $I$ of differing coordinates and their common string outside $I$.
Within a group, $t=|I|$, and the right endpoint complements the left endpoint on $I$.
Partition the left strings restricted to $I$ by cosets of the image of $G_t$.
Each class consists of $L$ disjoint edges.
For distinct left endpoints $u,u'$ in one class, the distance between $u$ and the partner of $u'$ equals
$$
t-\wt\bigl((u+u')|_I\bigr)<a.
$$
Thus no crossed pair is an edge in the entire graph.
Counting the edges gives the bounds on $J$.
\end{proof}

\paragraph{Parameters and labels.}
Take the graph $F$ of Section~\ref{sec:sampling}.
Choose
$$
L=2^{\lceil\log(256d^2)\rceil}, \qquad h=L^4, \qquad B=\lfloor D^4/h\rfloor, \qquad H=Bh, \qquad v=DH.
$$
Give each row and each column of $F$ a block of $H$ vertices.
Partition each block into $B$ groups of size $h$.
In every present cell place a copy of Lemma~\ref{lem:tiles} on each pair of groups, one from either side.
Each such copy is a tile.
A word has label $(x,y,p,q,c)$, where $(x,y)$ is a present cell, $p,q\in[B]$ select the tile, and $c\in[J]$ selects the induced matching in it.
Use identical local vertex labels, matching indices and bit orders in every tile.
All endpoints of a word lie in one tile, so the word remains an induced matching after tiling.
We have
\begin{equation}\label{eq:parameters}
M=\tfrac12 D(D-1)B^2J, \qquad N=ML=\Theta(v^2)=\Theta(D^{10}), \qquad N\le D^{10}.
\end{equation}
Indeed $h$ is polynomial in $d$, so $H=(1-o(1))D^4$.
Also $k=\Theta(\log M)$ and $16\lceil k\log M\rceil\le L$ for large $d$.
Lemmas~\ref{lem:lower} and~\ref{lem:sampling} therefore apply.

\paragraph{Reading the bits.}
Call the $v$ left vertices row ports.
Replace each right vertex $b$ by two column ports $(b,0)$ and $(b,1)$.
An edge $(a,b)$ representing bit $X_{i,\ell}$ becomes exactly the edge $(a,(b,X_{i,\ell}))$.
Denote the resulting graph by $P_X$.
Each adjacency entry is a constant, one raw input bit, or its complement.

\begin{lemma}\label{lem:read}
A public Boolean circuit of size $O(v)$ and fan-in at most two can check $k$ proposed word labels and $k$ proposed words $Z_1,\ldots,Z_k$.
It checks the label ranges, \eqref{eq:cells}, and $\sum_i PZ_i=0$.
For valid labels satisfying \eqref{eq:cells} it selects exactly $kL$ row ports and $kL$ column ports.
The selected subgraph of $P_X$ has a perfect matching precisely when every proposed word equals the indicated input word.
\end{lemma}

\begin{proof}
For each requested word select the left endpoints of its ordered edges and the right copies of signs given by the proposed bits.
Equation~\eqref{eq:cells} rules out edges between different requested cells.
Lemma~\ref{lem:tiles} rules out crossed edges within each requested word.
The selected graph therefore contains just the intended pairs whose bits are correct.
A discrepancy isolates both endpoints of its pair.

The range, inner-product and linear tests use polynomially many gates in $d$.
Decode the $k$ row and column labels into indicators for their blocks.
Within each block gather an active flag, the relevant tile index and the matching index.
For a column block gather the proposed word as well.
Each gathered bit is a disjunction of $k$ candidate bits gated by their block indicators.
Since the selected blocks on either side are distinct, this costs $O(Dk(\log v+L))$ gates and produces the unique active record at each used block.

In each block, decode the tile index into $B$ indicators starting from the active flag.
A binary prefix tree has $O(B)$ nodes after padding to the next power of two.
Independently compute the pattern inside a tile.
Decode the matching index into $J$ indicators, and for each local row position take the disjunction over matchings using it.
For each signed column position, conjoin each participating matching indicator with the test of the corresponding proposed bit.
These patterns cost $O(hJ)$ gates per block.
Reuse each pattern for every tile index, taking a final conjunction with the corresponding tile indicator at each port.
Thus the total size is
$$
\poly(d)+O\bigl(Dk(\log v+L)+D(B+hJ+Bh)\bigr)=O(v),
$$
since $hJ\le L^{11}$ and $v=DBh$.
The circuit has no access to $X$.
\end{proof}

\section{Enforcing the selected pairs in a Hamiltonian cycle}\label{sec:cycle}

The circuit specifies the endpoints.
We now make a cycle use exactly these endpoints, with one possible arc per compatible pair.
We give the details since replacing every possible arc by even one extra vertex would lose the quadratic bound.

\begin{lemma}\label{lem:cycle}
Let $P_X$ denote a bipartite graph on $u$ ports in total, and let a public Boolean circuit with $g$ gates, fan-in at most two and at most $g$ input bits check a guessed string and output one selection bit per port.
On every accepted guess it selects $q\ge 1$ ports on each side.
There is a directed graph on $O(g+u+q)$ vertices that is Hamiltonian if and only if some accepted guess selects a subgraph with a perfect matching.
It has a public spanning directed path independent of $X$, whose closing arc is absent.
Each arc predicate is constant or one entry of $P_X$.
\end{lemma}

\begin{proof}
Add $q$ dummy ports on each side joined by a fixed perfect matching, with no other incident edges in the bipartite graph.
A new bit $b$ selects the mode.
For $b=0$ require the original circuit to accept and use its port selections, leaving the dummy ports unselected.
For $b=1$ accept every guess and select exactly the dummy ports.
This costs $O(g+u+q)$ gates.
We first build a graph allowing both modes, then delete one arc.

\paragraph{Constraints.}
Write $\One$ for a constraint requiring exactly one listed literal to be true.
Use one variable per primary input or gate output, shared by all its uses.
Discard unused inputs.
Negation $z=\neg x$ uses $\One(x,z)$.
For $z=x\land y$ introduce four fresh variables $w_{ij}$ and impose
$$
\One(w_{00},w_{01},w_{10},w_{11}), \qquad \One(\neg x,w_{10},w_{11}), \qquad \One(\neg y,w_{01},w_{11}), \qquad \One(\neg z,w_{11}).
$$
Exactly the variable indexed by the two input bits is true.
Unit constraints fix constants and require acceptance.
These gates suffice for bounded fan-in Boolean circuits with constant overhead.
Add $\One(b,\neg b)$ so both signs occur.
The total number of literal occurrences is $O(g+u+q)$.

\paragraph{Two ways to visit an occurrence.}
Make a separate token for each literal occurrence and an extra token for each port, the latter labeled by the positive literal of its selection bit.
A token is a bidirected three-vertex path $A\leftrightarrow M\leftrightarrow B$.
The middle vertex has no external neighbors.
In a Hamiltonian cycle the predecessor and successor of $M$ are distinct, so every token is traversed intact.
We use $A,M,B$ for an assignment traversal and $B,M,A$ for a test traversal.
External arcs for the assignment enter at $A$ and leave at $B$.
External arcs for the test enter at $B$ and leave at $A$.
Thus no traversal can switch roles inside a token.

\paragraph{Assignment and tests.}
Give each variable a distinct entry and exit, and two branches between them.
Branch $j\in\{0,1\}$ traverses in assignment order all tokens of that variable whose literals are false when its value is $j$, in a fixed sequence.
Use a direct arc for an empty branch.
There are no private internal vertices on a branch other than its tokens.
For each constraint provide a separate entry and exit with one parallel route per occurrence, each traversing that occurrence's token in test order.

For the port test take vertices $C_0,\ldots,C_q$.
From each $C_i$ with $i<q$, allow entry to every row token in test order.
Allow a row token to lead to a column token in test order exactly for the edges of the enlarged bipartite graph.
Every column token in test order may lead to any $C_j$ with $j>0$.
Use $C_0,C_q$ as the entry and exit of this test.
Link the variable sections, the constraint sections and the port test in a ring by an arc from each exit to the next entry.
These are all the arcs.
Each linking arc is forced since its tail has no other outgoing arc.

Each variable entry forces one full branch since the orientation at each token fixes the next arc of that branch.
Conversely, any token traversed in assignment order traces back along its unique assignment predecessors to the variable entry.
Thus the remaining tokens correspond exactly to true literals.
Each constraint entry must use one such token, and no other section can consume another true occurrence of this constraint.
This enforces every exact-one constraint.
The $q$ selected row tokens and $q$ selected column tokens must be visited in pairs joined by allowed arcs, giving a perfect matching.
The order of the $C_i$'s cannot change this conclusion.
Conversely, given a satisfying assignment and a perfect matching, take the indicated branches, visit the unique true occurrence of each constraint, and use one matched pair between $C_{i-1}$ and $C_i$ for each $1\le i\le q$.
This visits every vertex exactly once and closes the ring.

\paragraph{A fixed spanning path.}
Delete the first arc of branch $1$ for variable $b$.
Both branches are nonempty since both signs occur.
Now only the original mode is possible in a Hamiltonian cycle.
Before deletion, a fixed guess with $b=1$ and its computed wire values gives a public cycle using only the dummy pairs in the port test.
Removing the designated arc leaves a specified spanning path for every $X$.
The construction has a constant number of vertices per token, constraint, variable and connector, which proves the size bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Lemma~\ref{lem:cycle} to Lemma~\ref{lem:read}, with $q=kL$.
A Hamiltonian cycle exists exactly when a valid list satisfies \eqref{eq:function}, since Lemma~\ref{lem:sampling} identifies the support and the selected pairs enforce every guessed bit.
The graph has $O(v)$ vertices.
The spanning path is public.

Replace each directed vertex $u$ by an undirected three-vertex path $u^-,u^0,u^+$ and each arc $u\to z$ by $\{u^+,z^-\}$.
Every middle vertex has degree two.
Orienting a Hamiltonian cycle to traverse one triple from minus to plus forces this order in every triple, so contraction gives a directed Hamiltonian cycle.
Expansion proves the converse.
The public directed path expands to an undirected spanning path whose endpoints are nonadjacent.

The resulting graph has at most $CD^5$ vertices for an absolute constant $C$ and all sufficiently large $d$.
For any sufficiently large desired $n$, use the largest $d$ with $C2^{5d}\le n$.
Then $D^5>n/(32C)$.
Subdivide one internal edge of a triple along the public path to reach exactly $n$ vertices.
That edge was forced by the degree-two middle vertex, and any inserted path is forced as well.
This preserves Hamiltonicity and the public spanning path.
Relabel its vertices consecutively and assign distance one to edges and two to distinct nonadjacent pairs.

All public choices, including the matrices and the relabeling, depend only on the size.
A requested distance is constant or determined by one raw bit.
Reversible computation can fetch that bit, write the distance, and erase the bit with at most two queries, also in superposition.
By Lemma~\ref{lem:lower} and \eqref{eq:parameters}, the required number of queries is $\Omega(N)=\Omega(D^{10})=\Omega(n^2)$.
\end{proof}

\begin{corollary}\label{cor:tour}
Exact metric TSP has quantum query complexity $\Theta(n^2)$ both for the value and for an optimal tour.
Finding a tour of length $n$ still requires $\Omega(n^2)$ queries if the optimum is promised to be $n$, even under the path conditions of Theorem~\ref{thm:main}.
\end{corollary}

\begin{proof}
To decide the two cases, run the promised search algorithm up to its worst-case query budget on positive instances.
Check that its output is a permutation and query the $n$ tour edges.
Accept only a tour of length $n$.
On a negative instance no such tour exists.
On a positive instance the success probability is at least $2/3$.
The extra $n$ queries do not affect the quadratic bound.
\end{proof}

The same decision argument applies to a value estimate of absolute error strictly below $1/2$.
The relative gap is $1/n$.
The proof counts accesses to individual matrix entries and leaves all other computation free.
In particular, the quadratic upper bound uses unrestricted computation after the matrix is known.

\end{document}